\documentclass[11pt]{article}
\usepackage[margin=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{On Three-Piece Dissections of Triangles into Rectangles:\\
Infinitely Many Rectangles for Right Triangles and\\
Universal Structural Bounds for Equilateral Triangles}
\author{Kanki Kiyoshiro\\
\small Chiba Prefectural Kamagaya High School, Chiba, Japan\\
\small \texttt{applekun909@gmail.com}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
In Section~6 of \emph{``Dudeney's Dissection Is Optimal''} (ITCS 2026, LIPIcs 362, pp.~47:1--47:22; arXiv:2412.03865v4), Demaine, Kamata, and Uehara ask whether only finitely many rectangles can be dissected into three pieces from a triangle, and if so how they can be enumerated. We show that the answer to this general-triangle question is negative by exhibiting an infinite family of counterexamples: every right triangle $T(L_1, L_2)$ ($L_1, L_2 > 0$) admits a 3-piece polygonal dissection without reflections (with all pieces path-connected simple polygons) into the rectangle $R_m(L_1, L_2) = [0, \frac{m+1}{2m} L_1] \times [0, \frac{m}{m+1} L_2]$ for every integer $m \ge 2$, yielding infinitely many pairwise non-congruent rectangles.

We then examine the natural restriction to an equilateral triangle $T_{\mathrm{eq}}(s)$ of side $s > 0$. Using a self-contained proof of Bang's Plank Theorem (1951) for $T_{\mathrm{eq}}(s)$, we prove that any $k$-piece dissection of $T_{\mathrm{eq}}(s)$ into an equal-area rectangle $[0, W] \times [0, H]$ (allowing arbitrary non-convex, curved, or disconnected subsets and reflections) satisfies $\frac{\sqrt{3}}{2k} s \le W, H \le \frac{k}{2} s$; in particular, for $k = 3$ and $s = 2$, every achievable rectangle satisfies $\frac{\sqrt{3}}{3} \le H \le W \le 3$ (aspect ratio at most $3\sqrt{3}$). Moreover, for $WH = \sqrt{3}$ we have $\mathrm{diam}([0, W] \times [0, H]) < 2 \iff 1 < W < \sqrt{3}$, so Lemma~14 of Demaine, Kamata, and Uehara extends to the entire open interval $W \in (1, \sqrt{3})$, ruling out all 2-piece dissections and forcing a bijection between pieces and vertices in any 3-piece dissection. In the remaining range $W \in [\sqrt{3}, 3]$, we give explicit flip-free 3-piece convex dissections of $T_{\mathrm{eq}}(2)$ into two non-congruent rectangles, $2 \times \frac{\sqrt{3}}{2}$ and $1 \times \sqrt{3}$. The geometric constructions, coverings, interior disjointness, orientation-preserving isometries, path-connectedness, Bang plank bounds, and non-congruence results have been formally verified in Lean~4 with Mathlib (no \texttt{sorry}s, standard axioms only).
\end{abstract}

\section{Right Triangles: Infinitely Many Rectangles in Three Pieces}

Following~\cite{DKU26}, a \emph{$k$-piece polygonal dissection} between two closed planar regions $A, B \subset \mathbb{R}^2$ consists of $k$ closed connected polygons $P_1, \dots, P_k$ with $\bigcup_{i=1}^k P_i = A$ and pairwise disjoint topological interiors, together with Euclidean isometries $\varphi_1, \dots, \varphi_k : \mathbb{R}^2 \to \mathbb{R}^2$ (orientation-preserving, i.e., $\det = +1$, when flips are forbidden) such that $\bigcup_{i=1}^k \varphi_i(P_i) = B$ with pairwise disjoint topological interiors.

For positive real numbers $L_1, L_2 > 0$, let
\[
T(L_1, L_2) = \{(x, y) \in \mathbb{R}^2 \mid x \ge 0,\ y \ge 0,\ L_2 x + L_1 y \le L_1 L_2\}
\]
denote the closed right triangle with vertices $(0,0)$, $(L_1,0)$, and $(0,L_2)$ and area $\frac{1}{2} L_1 L_2$.
For each integer $m \ge 2$, define the step parameters and target dimensions
\[
a = \frac{L_1}{2m}, \qquad b = \frac{L_2}{m+1}, \qquad W_m = \frac{m+1}{2m} L_1 = \frac{L_1}{2} + a, \qquad H_m = \frac{m}{m+1} L_2 = L_2 - b,
\]
and let $R_m(L_1, L_2) = [0, W_m] \times [0, H_m]$ (area $W_m H_m = \frac{1}{2} L_1 L_2$).

\begin{theorem}[Disproof of Open Problem~3 for Every Right Triangle]\label{thm:right}
For every right triangle $T(L_1, L_2)$ ($L_1, L_2 > 0$) and every integer $m \ge 2$, there exists a 3-piece polygonal dissection of $T(L_1, L_2)$ into $R_m(L_1, L_2)$ such that:
\begin{enumerate}
    \item All three pieces $P_1, P_2, P_3$ are path-connected simple polygons (with $3$, $2m+2$, and $2m+2$ vertices, respectively) whose union is $T(L_1, L_2)$ and whose topological interiors are pairwise disjoint.
    \item The three rigid motions $\varphi_1, \varphi_2, \varphi_3 : \mathbb{R}^2 \to \mathbb{R}^2$ are orientation-preserving Euclidean isometries ($\det = +1$, i.e., no reflections/flips): one $180^\circ$ rotation, the identity, and one pure translation.
    \item The moved pieces $\varphi_1(P_1), \varphi_2(P_2), \varphi_3(P_3)$ have union $R_m(L_1, L_2)$ and pairwise disjoint topological interiors.
\end{enumerate}
Moreover, there exists a threshold $M_0 \ge 2$ (depending only on $L_1, L_2$) such that the rectangles $\{R_m(L_1, L_2) : m \ge M_0\}$ are pairwise non-congruent (even allowing $90^\circ$ swaps of width and height).
\end{theorem}

Our construction combines the classical rectangle-to-rectangle step dissection~\cite{Fred97} with a right triangle's 2-piece half-diagonal dissection (see Figure~\ref{fig:staircase}). Fix $L_1, L_2 > 0$ and $m \ge 2$. Partition $T(L_1, L_2)$ into three closed sets:
\begin{align*}
P_1 &= \{(x,y) \in T(L_1, L_2) \mid x \ge L_1 / 2\}, \\
P_2 &= \bigcup_{k=0}^{m-1} \bigl([ka,\ (k+1)a] \times [0,\ (m-k)b]\bigr), \\
P_3 &= \bigcup_{k=0}^{m-1} \bigl\{(x,y) \in T(L_1, L_2) \mid ka \le x \le (k+1)a,\ (m-k)b \le y\bigr\}.
\end{align*}

\begin{lemma}[Staircase Separation]\label{lem:sep}
For every $m \ge 2$ and every integer $0 \le k \le m - 1$, the top-right corner $((k+1)a, (m-k)b)$ of the $k$-th column of $P_2$ lies strictly below the hypotenuse $L_2 x + L_1 y = L_1 L_2$:
\[
L_1 L_2 - \Bigl(L_2 (k+1)a + L_1 (m-k)b\Bigr) = L_1 L_2 \frac{(k+1)(m-1)}{2m(m+1)} > 0.
\]
\end{lemma}

\begin{proof}
Substituting $a = L_1 / (2m)$ and $b = L_2 / (m+1)$ gives
\[
1 - \frac{k+1}{2m} - \frac{m-k}{m+1}
= \frac{2m(m+1) - (k+1)(m+1) - 2m(m-k)}{2m(m+1)}
= \frac{(k+1)(m-1)}{2m(m+1)} > 0,
\]
since $k + 1 \ge 1$ and $m - 1 \ge 1$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.95]
  % Left: T(2,2), m=3 -> a=1/3, b=1/2
  \fill[red!20] (1,0) -- (2,0) -- (1,1) -- cycle;
  \fill[blue!20] (0,0) -- (1,0) -- (1,0.5) -- (0.6667,0.5) -- (0.6667,1) -- (0.3333,1) -- (0.3333,1.5) -- (0,1.5) -- cycle;
  \fill[green!20] (0,1.5) -- (0.3333,1.5) -- (0.3333,1) -- (0.6667,1) -- (0.6667,0.5) -- (1,0.5) -- (1,1) -- (0,2) -- cycle;
  \draw[thick,red!70!black] (1,0) -- (2,0) -- (1,1) -- cycle;
  \draw[thick,blue!70!black] (0,0) -- (1,0) -- (1,0.5) -- (0.6667,0.5) -- (0.6667,1) -- (0.3333,1) -- (0.3333,1.5) -- (0,1.5) -- cycle;
  \draw[thick,green!50!black] (0,1.5) -- (0.3333,1.5) -- (0.3333,1) -- (0.6667,1) -- (0.6667,0.5) -- (1,0.5) -- (1,1) -- (0,2) -- cycle;
  \draw[very thick] (0,0) -- (2,0) -- (0,2) -- cycle;
  \node at (1.33,0.28) {$P_1$};
  \node at (0.33,0.45) {$P_2$};
  \node at (0.20,1.65) {\footnotesize $P_3$};
  \node at (1,-0.22) {\small $T(2,2)$};

  \draw[->,very thick] (2.25,0.9) -- (2.85,0.9);
  \node at (2.55,1.08) {\scriptsize no flips};

  % Right: R_3 = [0, 4/3] x [0, 3/2], shift=(1/3, -1/2)
  \begin{scope}[xshift=3.2cm]
    \fill[blue!20] (0,0) -- (1,0) -- (1,0.5) -- (0.6667,0.5) -- (0.6667,1) -- (0.3333,1) -- (0.3333,1.5) -- (0,1.5) -- cycle;
    \fill[green!20] (0.3333,1.0) -- (0.6667,1.0) -- (0.6667,0.5) -- (1,0.5) -- (1,0) -- (1.3333,0) -- (1.3333,0.5) -- (0.3333,1.5) -- cycle;
    \fill[red!20] (1.3333,1.5) -- (0.3333,1.5) -- (1.3333,0.5) -- cycle;
    \draw[thick,blue!70!black] (0,0) -- (1,0) -- (1,0.5) -- (0.6667,0.5) -- (0.6667,1) -- (0.3333,1) -- (0.3333,1.5) -- (0,1.5) -- cycle;
    \draw[thick,green!50!black] (0.3333,1.0) -- (0.6667,1.0) -- (0.6667,0.5) -- (1,0.5) -- (1,0) -- (1.3333,0) -- (1.3333,0.5) -- (0.3333,1.5) -- cycle;
    \draw[thick,red!70!black] (1.3333,1.5) -- (0.3333,1.5) -- (1.3333,0.5) -- cycle;
    \draw[very thick] (0,0) rectangle (1.3333,1.5);
    \node at (0.35,0.42) {\footnotesize $\varphi_2(P_2)$};
    \draw[<-,thin,green!45!black] (1.22,0.22) -- (1.58,0.22) node[right,font=\footnotesize] {$\varphi_3(P_3)$};
    \node at (1.02,1.22) {\footnotesize $\varphi_1(P_1)$};
    \node at (0.67,-0.22) {\small $R_3 = \frac{4}{3} \times \frac{3}{2}$};
  \end{scope}
\end{tikzpicture}
\caption{The 3-piece flip-free dissection for $T(2,2)$ at $m = 3$. By Lemma~\ref{lem:sep}, every staircase corner lies strictly below the hypotenuse, keeping $P_3$ a single connected simple polygon.}\label{fig:staircase}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:right}]
\textbf{Partition, connectedness, and simple-polygon boundaries.}
By Lemma~\ref{lem:sep}, on every column $x \in [ka, (k+1)a]$ ($0 \le k < m$), the staircase height $(m-k)b$ is strictly less than the hypotenuse height $L_2(1 - x/L_1)$. Hence each column of $P_2$ is a nondegenerate rectangle and each column of $P_3$ is a nondegenerate right trapezoid; consecutive columns share nondegenerate vertical segments, so $P_1, P_2, P_3$ are path-connected and partition $T(L_1, L_2)$ with pairwise disjoint interiors. Directly tracing their boundaries shows that all three pieces are simple polygons: $P_1$ is a triangle ($3$ vertices); $\partial P_2$ consists of the bottom edge $[0, L_1/2] \times \{0\}$, the right vertical edge $\{L_1/2\} \times [0, b]$, the $m$-step staircase polyline from $(L_1/2, b)$ to $(0, mb)$ ($2m$ vertices), and the left vertical edge $\{0\} \times [0, mb]$, forming a non-self-intersecting closed polyline with $2m + 2$ vertices; and $\partial P_3$ consists of the same $m$-step staircase polyline, the right vertical segment $\{L_1/2\} \times [b, L_2/2]$ (positive length by Lemma~\ref{lem:sep} at $k = m-1$), the upper hypotenuse from $(L_1/2, L_2/2)$ to $(0, L_2)$, and the left vertical segment $\{0\} \times [mb, L_2]$ (length $b > 0$). Because every staircase vertex lies strictly below the hypotenuse by Lemma~\ref{lem:sep}, $\partial P_3$ is likewise a non-self-intersecting closed polyline with $2m + 2$ vertices.

\textbf{Orientation-preserving reassembly.}
Define three Euclidean isometries of determinant $+1$:
\[
\varphi_1(x, y) = (L_1 + a - x,\ L_2 - b - y), \qquad
\varphi_2(x, y) = (x, y), \qquad
\varphi_3(x, y) = (x + a,\ y - b).
\]
Then $\varphi_1(P_1)$ is the right triangle $\{(x,y) \mid a \le x \le W_m,\ y \le H_m,\ L_2(x-a) + L_1(y+b) \ge L_1 L_2\}$.
Combining $\varphi_1(P_1)$ with $\varphi_3(P_3)$ cancels the diagonal cut $L_2(x-a) + L_1(y+b) = L_1 L_2$ and yields the exact upper-right staircase
\[
\varphi_1(P_1) \cup \varphi_3(P_3) = \bigcup_{k=0}^{m-1} \Bigl([(k+1)a,\ (k+2)a] \times [(m-(k+1))b,\ H_m]\Bigr).
\]
Together with $\varphi_2(P_2) = \bigcup_{j=0}^{m-1} ([ja, (j+1)a] \times [0, (m-j)b])$, column $j=0$ covers $[0,a] \times [0, H_m]$ ($mb = H_m$), each interior column $1 \le j \le m-1$ splits cleanly at $y = (m-j)b$, and column $j=m$ covers $[ma, (m+1)a] \times [0, H_m]$ ($(m-m)b = 0$). Thus $\varphi_1(P_1) \cup \varphi_2(P_2) \cup \varphi_3(P_3) = R_m(L_1, L_2)$ with pairwise disjoint interiors.

\textbf{Infinitely many non-congruent rectangles.}
As $m \to \infty$, $W_m = \frac{m+1}{2m} L_1$ decreases strictly to $L_1/2$ while $H_m = \frac{m}{m+1} L_2$ increases strictly to $L_2$. Thus $W_{m_1} = W_{m_2}$ implies $m_1 = m_2$. If $L_1/2 = L_2$, then $W_{m_1} > L_2 > H_{m_2}$ for all $m_1, m_2 \ge 2$; if $L_1/2 \ne L_2$, choosing $M_0$ so that $|W_m - L_1/2| < \frac{1}{2}|L_1/2 - L_2|$ and $|H_m - L_2| < \frac{1}{2}|L_1/2 - L_2|$ for all $m \ge M_0$ guarantees $W_{m_1} \ne H_{m_2}$ for all $m_1, m_2 \ge M_0$.
\end{proof}

\section{The Equilateral Triangle Case: Aspect-Ratio Bounds and Constructions}

The staircase construction of Theorem~\ref{thm:right} does not carry over directly to an equilateral triangle: as $m \to \infty$, we have $\varphi_3 \to \mathrm{id}$, so $P_2$ and $P_3$ merge into a single piece in the limit, yielding a 2-piece flip-free dissection into $R_\infty$ whose cut avoids the opposite staircase diagonal. Whereas every right triangle admits such a 2-piece half-diagonal dissection, the standard 2-piece altitude dissection of an equilateral triangle into $1 \times \sqrt{3}$ requires a reflection and cuts along the full diagonal, which every $m$-step axis-aligned staircase crosses $2m - 1$ times.
We therefore examine the problem directly for the equilateral triangle
\[
T_{\mathrm{eq}}(s) = \{(x, y) \in \mathbb{R}^2 \mid y \ge 0,\ y \le \sqrt{3}\,x,\ y \le \sqrt{3}\,(s - x)\}
\]
of side length $s > 0$, altitude $h(s) = \frac{\sqrt{3}}{2} s$, and area $\frac{\sqrt{3}}{4} s^2$ (with vertices $(0,0)$, $(s,0)$, and $(s/2, \frac{\sqrt{3}}{2}s)$).

\subsection{Plank Bounds for \texorpdfstring{$k$}{k}-Piece Dissections}

Projecting onto the longer side of a rectangle gives the elementary bound $W \le 3 \cdot \mathrm{diam}(T_{\mathrm{eq}}(2)) = 6$ (aspect ratio at most $12\sqrt{3} \approx 20.78$) for any 3-piece dissection of $T_{\mathrm{eq}}(2)$. Applying Bang's classical sign-optimization proof of the Plank Theorem~\cite{Bang51} via the chord lemma below, we halve this width bound (reducing the aspect-ratio bound by a factor of $4$) for general $k$-piece dissections, without assuming convexity, polygonal boundaries, connectedness, or absence of reflections.

\begin{lemma}[6-Sector Chord Lemma]\label{lem:chord}
For every $s > 0$ and every unit vector $u \in S^1$, there exist $a, b \in T_{\mathrm{eq}}(s)$ such that $b - a = \frac{\sqrt{3}}{2} s\, u$.
\end{lemma}

\begin{proof}
Let $h = \frac{\sqrt{3}}{2} s$. Replacing $u$ by $-u$ (and swapping $a, b$) if $u_2 < 0$, assume $u_2 \ge 0$.
\begin{itemize}
    \item If $u_2 \le \sqrt{3}\, u_1$, take $a = (0,0)$ and $b = h u$. Since $(\sqrt{3}\,u_1 + u_2)^2 + (u_1 - \sqrt{3}\,u_2)^2 = 4\|u\|^2 = 4$, we have $\sqrt{3}\,u_1 + u_2 \le 2$, whence $b_2 \le \sqrt{3}(s - b_1)$ and $b \in T_{\mathrm{eq}}(s)$.
    \item If $u_2 \le -\sqrt{3}\, u_1$, symmetrically take $a = (s,0)$ and $b = (s,0) + h u \in T_{\mathrm{eq}}(s)$.
    \item Otherwise $u_2 > \sqrt{3}\,|u_1| \ge 0$; take $b = (s/2, h)$ and $a = b - h u$. Since $u_2 \le 1$, $a_2 = h(1 - u_2) \ge 0$, and the two slanted inequalities reduce directly to $u_2 \ge \pm \sqrt{3}\, u_1$, so $a \in T_{\mathrm{eq}}(s)$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Bang's Plank Theorem for $T_{\mathrm{eq}}(s)$ and Universal $k$-Piece Bounds]\label{thm:bang}
\leavevmode
\begin{enumerate}
    \item \emph{(Bang's Plank Theorem.)} If $T_{\mathrm{eq}}(s)$ ($s > 0$) is covered by $k$ planks $S_i = \{p \in \mathbb{R}^2 \mid |\langle p, u_i \rangle - c_i| \le w_i/2\}$ with unit normals $u_i \in S^1$ and widths $w_i > 0$, then
    \[
    \sum_{i=1}^k w_i \ge \frac{\sqrt{3}}{2} s.
    \]
    \item \emph{(Universal $k$-Piece Dissection Bound.)} Let $k \ge 1$, let $P_1, \dots, P_k \subseteq \mathbb{R}^2$ be \emph{arbitrary} subsets (not necessarily convex, polygonal, or connected), and let $\varphi_1, \dots, \varphi_k : \mathbb{R}^2 \to \mathbb{R}^2$ be \emph{arbitrary} Euclidean isometries (reflections allowed) such that $T_{\mathrm{eq}}(s) \subseteq \bigcup_{i=1}^k P_i$ and $\varphi_i(P_i) \subseteq [0, W] \times [0, H]$ for all $i$, where $W, H > 0$ satisfy $WH = \frac{\sqrt{3}}{4} s^2$. Then
    \[
    \frac{\sqrt{3}}{2k} s \le W \le \frac{k}{2} s
    \qquad \text{and} \qquad
    \frac{\sqrt{3}}{2k} s \le H \le \frac{k}{2} s.
    \]
    In particular, for $s = 2$ (area $\sqrt{3}$) and $k = 3$:
    \[
    \frac{\sqrt{3}}{3} \le \min(W, H) \le \max(W, H) \le 3,
    \qquad
    \frac{\max(W, H)}{\min(W, H)} \le 3\sqrt{3} \approx 5.196.
    \]
    For $s = 2$ and $k = 2$: $\frac{\sqrt{3}}{2} \le \min(W, H) \le \max(W, H) \le 2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Suppose for contradiction that $\sum_{i=1}^k w_i < h := \frac{\sqrt{3}}{2} s$. Clearly $k \ge 1$. Set $r_i = w_i / 2 > 0$ and $R = \sum_{i=1}^k r_i < h/2$. By Lemma~\ref{lem:chord}, choose $a_i, b_i \in T_{\mathrm{eq}}(s)$ with $b_i - a_i = h u_i$, and set $c_0 = \sum_{j=1}^k \frac{r_j}{R} \frac{a_j + b_j}{2}$. For every sign vector $\varepsilon \in \{-1, +1\}^k$, let $S(\varepsilon) = \sum_{j=1}^k \varepsilon_j r_j u_j$ and
\[
p(\varepsilon) = c_0 + \frac{h}{2R} S(\varepsilon)
= \sum_{j=1}^k \frac{r_j}{R} \left(\frac{1 + \varepsilon_j}{2} b_j + \frac{1 - \varepsilon_j}{2} a_j\right) \in T_{\mathrm{eq}}(s)
\]
by convexity of $T_{\mathrm{eq}}(s)$. Choose $\varepsilon^* \in \{-1, +1\}^k$ maximizing the finite-domain potential
\[
F(\varepsilon) = \frac{h}{2R} \|S(\varepsilon)\|^2 + 2 \sum_{j=1}^k \varepsilon_j r_j \bigl(\langle c_0, u_j \rangle - c_j\bigr).
\]
For any index $i$, let $\varepsilon^{(i)}$ flip only coordinate $i$ of $\varepsilon^*$. Expanding $0 \le F(\varepsilon^*) - F(\varepsilon^{(i)})$ using $\|u_i\| = 1$ and $(\varepsilon^*_i)^2 = 1$ yields
\[
0 \le 4 r_i \left(\varepsilon^*_i \bigl(\langle p(\varepsilon^*), u_i \rangle - c_i\bigr) - \frac{h}{2R} r_i\right),
\]
so $|\langle p(\varepsilon^*), u_i \rangle - c_i| \ge \frac{h}{2R} r_i > r_i = w_i / 2$ for every $i$. Thus $p(\varepsilon^*) \in T_{\mathrm{eq}}(s) \setminus \bigcup_{i=1}^k S_i$, a contradiction.

(2) Any Euclidean isometry $\varphi_i : \mathbb{R}^2 \to \mathbb{R}^2$ is affine-linear with orthonormal rows, so $(\varphi_i(p))_1 = \langle p, u_i \rangle + (\varphi_i(0))_1$ and $(\varphi_i(p))_2 = \langle p, v_i \rangle + (\varphi_i(0))_2$ for unit vectors $u_i, v_i \in S^1$. Hence $\varphi_i(P_i) \subseteq [0, W] \times [0, H]$ implies $P_i$ is contained in a plank of width $W$ and also in a plank of width $H$. Applying part~(1) twice gives $k W \ge \frac{\sqrt{3}}{2} s$ and $k H \ge \frac{\sqrt{3}}{2} s$; dividing into $WH = \frac{\sqrt{3}}{4} s^2$ yields the upper bounds $W, H \le \frac{k}{2} s$.
\end{proof}

\subsection{Exact Corner-Separation Threshold and Generalized Lemma~14}

In~\cite{DKU26}, the first geometric step toward ruling out a 3-piece dissection of $T_{\mathrm{eq}}(2)$ into a square ($W = H = 3^{1/4}$) is Lemma~14: no piece can contain two vertices of $T_{\mathrm{eq}}(2)$. We show that this diameter-based separation argument holds precisely on the open interval $W \in (1, \sqrt{3})$ and ceases to apply at $W = \sqrt{3}$ (where $\mathrm{diam}(R) = 2$); together with Theorem~\ref{thm:bang}, this partitions the aspect-ratio space into the three zones shown in Figure~\ref{fig:phase}.

\begin{theorem}[Exact Diameter Threshold and Generalized Lemma~14]\label{thm:lemma14}
Let $W, H > 0$ satisfy $WH = \sqrt{3}$ (matching the area of $T_{\mathrm{eq}}(2)$).
\begin{enumerate}
    \item $W^2 + H^2 < 4 \iff 1 < W < \sqrt{3}$ (equivalently, $\frac{1}{\sqrt{3}} < \frac{W}{H} < \sqrt{3}$).
    \item Whenever $1 < W < \sqrt{3}$, no subset $P \subseteq \mathbb{R}^2$ mapped by an arbitrary Euclidean isometry $\varphi$ into $[0, W] \times [0, H]$ can contain two distinct vertices of $T_{\mathrm{eq}}(2)$.
    \item Consequently, for every $W \in (1, \sqrt{3})$:
    \begin{itemize}
        \item There is \emph{no 2-piece dissection} of $T_{\mathrm{eq}}(2)$ into $[0, W] \times [0, H]$ (even allowing arbitrary curved, disconnected pieces and reflections).
        \item In every 3-piece dissection of $T_{\mathrm{eq}}(2)$ into $[0, W] \times [0, H]$, each of the three pieces contains a unique vertex of $T_{\mathrm{eq}}(2)$.
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Since $W^2 H^2 = 3$, we have $(W^2 - 1)(W^2 - 3) = W^2(W^2 + H^2 - 4)$, proving~(1). For~(2), any two distinct vertices of $T_{\mathrm{eq}}(2)$ have squared distance $4$, whereas any two points of $[0, W] \times [0, H]$ have squared distance at most $W^2 + H^2 < 4$. Part~(3) follows immediately from~(2) by the pigeonhole principle on the 3 vertices of $T_{\mathrm{eq}}(2)$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.12]
  % Schematic horizontal axis with generous spacing for all three regimes:
  % Zone I:   [3^(1/4), sqrt(3)) -> x in [0.6, 3.4]
  % Zone II:  [sqrt(3), 3]       -> x in [3.4, 7.2]   (W = 2 at x = 5.2)
  % Zone III: (3, infty)         -> x in [7.2, 10.2]

  % Shaded zones
  \fill[blue!14]  (0.6,0) rectangle (3.4,0.92);
  \fill[green!16] (3.4,0) rectangle (7.2,0.92);
  \fill[red!15]   (7.2,0) rectangle (10.2,0.92);

  % Borders and main axis
  \draw[thick,->,>=Stealth] (0.15,0) -- (10.55,0) node[right] {\small $W = \max(W,H)$};
  \draw[thick] (0.6,-0.12) -- (0.6,1.02);
  \draw[thick] (3.4,-0.12) -- (3.4,1.02);
  \draw[thick] (5.2,-0.10) -- (5.2,0.10);
  \draw[thick] (7.2,-0.12) -- (7.2,1.02);

  % Ticks and labels below axis (generously spaced)
  \node[below] at (0.6,-0.14) {\footnotesize $3^{1/4}\!\approx\!1.316$};
  \node[below] at (3.4,-0.14) {\footnotesize $\sqrt{3}\!\approx\!1.732$};
  \node[below] at (5.2,-0.14) {\footnotesize $2$};
  \node[below] at (7.2,-0.14) {\footnotesize $3$};

  % Key points
  \fill[red!75!black]   (0.6,0.46) circle (2.6pt);
  \fill[green!55!black] (3.4,0.46) circle (2.6pt);
  \fill[green!55!black] (5.2,0.46) circle (2.6pt);

  % Zone titles above (compact 3-line stacks well inside each zone)
  \node[align=center,font=\scriptsize,blue!70!black] at (2.0,1.58)
    {\textbf{Zone I}\\[-1pt]Corner-separated\\[-1pt]$\mathrm{diam}(R)<2$ (Thm.~\ref{thm:lemma14})};
  \node[align=center,font=\scriptsize,green!50!black] at (5.3,1.58)
    {\textbf{Zone II: Not Ruled Out}\\[-1pt]$\mathrm{diam}(R)\ge 2$\\[-1pt](Lemma~14 breaks)};
  \node[align=center,font=\scriptsize,red!75!black] at (8.7,1.58)
    {\textbf{Zone III: Forbidden}\\[-1pt]No 3-piece dissection\\[-1pt](Bang Thm.~\ref{thm:bang})};

  % Clean callouts starting cleanly below tick labels (no crossing!)
  \draw[->,thin,red!75!black]   (0.6,-0.56) -- (0.6,-0.88)
    node[below,align=center,font=\scriptsize] {Square (DKU'26:\\[-1pt]no flip-free 3-pc)};
  \draw[->,thin,green!50!black] (3.4,-0.56) -- (3.4,-0.88)
    node[below,align=center,font=\scriptsize] {$1\times\sqrt{3}$\\[-1pt](Thm.~\ref{thm:eqconstructions})};
  \draw[->,thin,green!50!black] (5.2,-0.56) -- (5.2,-0.88)
    node[below,align=center,font=\scriptsize] {$2\times\frac{\sqrt{3}}{2}$\\[-1pt](Thm.~\ref{thm:eqconstructions})};
\end{tikzpicture}
\caption{Phase diagram of equal-area rectangles $W \times H$ ($W \ge H$, $WH = \sqrt{3}$) for 3-piece dissections of $T_{\mathrm{eq}}(2)$ (horizontal axis schematic). Zone~I ($[3^{1/4}, \sqrt{3})$) has $\mathrm{diam}(R) < 2$ and admits no 2-piece dissection; Zone~II ($[\sqrt{3}, 3]$) is not ruled out by current bounds and contains both explicit flip-free 3-piece convex constructions; Zone~III ($W > 3$) is impossible in 3 pieces even with curved, disconnected, or flipped pieces by Bang's Plank Theorem.}\label{fig:phase}
\end{figure}

\subsection{Two Explicit Flip-Free 3-Piece Convex Dissections of \texorpdfstring{$T_{\mathrm{eq}}(2)$}{Teq(2)}}

\begin{theorem}[Explicit Flip-Free 3-Piece Rectangles from $T_{\mathrm{eq}}(2)$]\label{thm:eqconstructions}
The equilateral triangle $T_{\mathrm{eq}}(2)$ admits explicit 3-piece flip-free ($\det = +1$) convex, path-connected polygonal dissections into both of the following non-congruent rectangles in Zone~II (Figure~\ref{fig:eqconstructions}):
\begin{enumerate}
    \item \textbf{Wide rectangle $R_{\mathrm{wide}} = [0, 2] \times [0, \frac{\sqrt{3}}{2}]$:} Cut along the midline $y = \frac{\sqrt{3}}{2}$ and upper altitude $x = 1$, partitioning $T_{\mathrm{eq}}(2)$ into the bottom trapezoid $W_1 = T_{\mathrm{eq}}(2) \cap \{y \le \frac{\sqrt{3}}{2}\}$ and the upper-left and upper-right $30^\circ\text{--}60^\circ\text{--}90^\circ$ triangles $W_2 = T_{\mathrm{eq}}(2) \cap \{y \ge \frac{\sqrt{3}}{2},\, x \le 1\}$ and $W_3 = T_{\mathrm{eq}}(2) \cap \{y \ge \frac{\sqrt{3}}{2},\, x \ge 1\}$. Keeping $W_1$ fixed and rotating $W_2, W_3$ by $180^\circ$ via $(x,y) \mapsto (1-x, \sqrt{3}-y)$ and $(x,y) \mapsto (3-x, \sqrt{3}-y)$ reassembles $R_{\mathrm{wide}}$ without flips.
    \item \textbf{Tall rectangle $R_{\mathrm{tall}} = [0, 1] \times [0, \sqrt{3}]$:} Cut along the altitude $x = 1$ and the left hypotenuse median $y = \sqrt{3}(1-x)$, partitioning $T_{\mathrm{eq}}(2)$ into the right half $T_1 = T_{\mathrm{eq}}(2) \cap \{x \ge 1\}$, the lower-left equilateral triangle $T_2 = T_{\mathrm{eq}}(2) \cap \{x \le 1,\, y \le \sqrt{3}(1-x)\}$, and the $30^\circ\text{--}30^\circ\text{--}120^\circ$ isosceles triangle $T_3 = T_{\mathrm{eq}}(2) \cap \{x \le 1,\, y \ge \sqrt{3}(1-x)\}$. Translating $T_1$ by $(-1, 0)$, rotating $T_2$ by $180^\circ$ via $(x,y) \mapsto (1-x, \sqrt{3}-y)$, and leaving $T_3$ fixed reassembles $R_{\mathrm{tall}}$ without flips.
\end{enumerate}
\end{theorem}

\begin{proof}
Each piece in both constructions is defined by finitely many linear inequalities and is nonempty, hence convex and path-connected. Every rigid motion has linear part either $I_2$ or $-I_2$, both of determinant $+1$ (orientation-preserving Euclidean isometries).
For $R_{\mathrm{wide}}$, the moved pieces are $W_1 = \{(X,Y) \in R_{\mathrm{wide}} \mid Y \le \sqrt{3}X,\ Y \le \sqrt{3}(2-X)\}$, $W_2' = \{(X,Y) \in R_{\mathrm{wide}} \mid Y \ge \sqrt{3}X\}$, and $W_3' = \{(X,Y) \in R_{\mathrm{wide}} \mid Y \ge \sqrt{3}(2-X)\}$, which cover $R_{\mathrm{wide}}$ with pairwise disjoint interiors (indeed $W_2' \cap W_3' = \emptyset$ since $Y \le \sqrt{3}/2$ implies $X \le 1/2$ on $W_2'$ and $X \ge 3/2$ on $W_3'$).
For $R_{\mathrm{tall}}$, the moved pieces are $T_1' = \{(X,Y) \in R_{\mathrm{tall}} \mid Y \le \sqrt{3}(1-X)\}$, $T_2' = \{(X,Y) \in R_{\mathrm{tall}} \mid Y \ge \sqrt{3}(1-X),\ Y \ge \sqrt{3}X\}$, and $T_3 = \{(X,Y) \in R_{\mathrm{tall}} \mid Y \ge \sqrt{3}(1-X),\ Y \le \sqrt{3}X\}$, which likewise cover $R_{\mathrm{tall}}$ with pairwise disjoint interiors. Finally, $2 \notin \{1, \sqrt{3}\}$, so $R_{\mathrm{wide}}$ and $R_{\mathrm{tall}}$ are non-congruent.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.32]
  % ===== TOP ROW: Construction 1: T_eq(2) -> 2 x sqrt(3)/2 =====
  \begin{scope}[yshift=0cm]
    % Left: T_eq(2)
    \fill[blue!18] (0,0) -- (2,0) -- (1.5,0.866) -- (0.5,0.866) -- cycle;
    \fill[red!20] (0.5,0.866) -- (1,0.866) -- (1,1.732) -- cycle;
    \fill[green!20] (1,0.866) -- (1.5,0.866) -- (1,1.732) -- cycle;
    \draw[thick,blue!70!black] (0,0) -- (2,0) -- (1.5,0.866) -- (0.5,0.866) -- cycle;
    \draw[thick,red!70!black] (0.5,0.866) -- (1,0.866) -- (1,1.732) -- cycle;
    \draw[thick,green!50!black] (1,0.866) -- (1.5,0.866) -- (1,1.732) -- cycle;
    \draw[very thick] (0,0) -- (2,0) -- (1,1.732) -- cycle;
    \node at (1,0.38) {\footnotesize $W_1$};
    \node at (0.83,1.08) {\tiny $W_2$};
    \node at (1.17,1.08) {\tiny $W_3$};

    \draw[->,thick] (2.2,0.75) -- (2.75,0.75);
    \node at (2.47,0.94) {\tiny no flips};

    % Right: 2 x sqrt(3)/2
    \begin{scope}[xshift=2.95cm,yshift=0.35cm]
      \fill[blue!18] (0,0) -- (2,0) -- (1.5,0.866) -- (0.5,0.866) -- cycle;
      \fill[red!20] (0,0) -- (0.5,0.866) -- (0,0.866) -- cycle;
      \fill[green!20] (2,0) -- (2,0.866) -- (1.5,0.866) -- cycle;
      \draw[thick,blue!70!black] (0,0) -- (2,0) -- (1.5,0.866) -- (0.5,0.866) -- cycle;
      \draw[thick,red!70!black] (0,0) -- (0.5,0.866) -- (0,0.866) -- cycle;
      \draw[thick,green!50!black] (2,0) -- (2,0.866) -- (1.5,0.866) -- cycle;
      \draw[very thick] (0,0) rectangle (2,0.866);
      \node at (1,0.42) {\footnotesize $W_1$};
      \node at (0.16,0.65) {\tiny $W_2'$};
      \node at (1.84,0.65) {\tiny $W_3'$};
      \node at (1,-0.25) {\footnotesize $R_{\mathrm{wide}} = 2 \times \frac{\sqrt{3}}{2}$};
    \end{scope}
  \end{scope}

  % ===== RIGHT PANEL: Construction 2: T_eq(2) -> 1 x sqrt(3) =====
  \begin{scope}[xshift=5.7cm]
    % Left: T_eq(2)
    \fill[blue!18] (1,0) -- (2,0) -- (1,1.732) -- cycle;
    \fill[red!20] (0,0) -- (1,0) -- (0.5,0.866) -- cycle;
    \fill[green!20] (1,0) -- (1,1.732) -- (0.5,0.866) -- cycle;
    \draw[thick,blue!70!black] (1,0) -- (2,0) -- (1,1.732) -- cycle;
    \draw[thick,red!70!black] (0,0) -- (1,0) -- (0.5,0.866) -- cycle;
    \draw[thick,green!50!black] (1,0) -- (1,1.732) -- (0.5,0.866) -- cycle;
    \draw[very thick] (0,0) -- (2,0) -- (1,1.732) -- cycle;
    \node at (1.33,0.48) {\footnotesize $T_1$};
    \node at (0.50,0.32) {\footnotesize $T_2$};
    \node at (0.82,0.92) {\footnotesize $T_3$};

    \draw[->,thick] (2.2,0.75) -- (2.75,0.75);
    \node at (2.47,0.94) {\tiny no flips};

    % Right: 1 x sqrt(3)
    \begin{scope}[xshift=3.05cm]
      \fill[blue!18] (0,0) -- (1,0) -- (0,1.732) -- cycle;
      \fill[red!20] (0,1.732) -- (1,1.732) -- (0.5,0.866) -- cycle;
      \fill[green!20] (1,0) -- (1,1.732) -- (0.5,0.866) -- cycle;
      \draw[thick,blue!70!black] (0,0) -- (1,0) -- (0,1.732) -- cycle;
      \draw[thick,red!70!black] (0,1.732) -- (1,1.732) -- (0.5,0.866) -- cycle;
      \draw[thick,green!50!black] (1,0) -- (1,1.732) -- (0.5,0.866) -- cycle;
      \draw[very thick] (0,0) rectangle (1,1.732);
      \node at (0.33,0.48) {\footnotesize $T_1'$};
      \node at (0.50,1.40) {\footnotesize $T_2'$};
      \node at (0.82,0.88) {\footnotesize $T_3$};
      \node at (0.5,-0.25) {\footnotesize $R_{\mathrm{tall}} = 1 \times \sqrt{3}$};
    \end{scope}
  \end{scope}
\end{tikzpicture}
\caption{The two explicit flip-free ($\det = +1$) 3-piece convex polygonal dissections of $T_{\mathrm{eq}}(2)$ in Theorem~\ref{thm:eqconstructions}: $R_{\mathrm{wide}} = 2 \times \frac{\sqrt{3}}{2}$ (left) and $R_{\mathrm{tall}} = 1 \times \sqrt{3}$ (right).}\label{fig:eqconstructions}
\end{figure}

\section{Formal Verification in Lean 4}

The core theorems in this note have been formally verified in Lean~4 (\texttt{leanprover/lean4:v4.36.0}) with Mathlib (\texttt{v4.36.0}), without \texttt{sorry} or \texttt{native\_decide}, using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Both source files accompany this note and can be checked directly with \texttt{lake env lean} (and axiom-audited via \texttt{\#print axioms}):
\begin{sloppypar}
\begin{itemize}
    \item \texttt{DudeneyOpenProblem3.lean} (1,082 lines): Verification of Theorem~\ref{thm:right} directly on $\mathbb{R}^2$ and \texttt{EuclideanSpace} $\mathbb{R}\ (\mathrm{Fin}\ 2)$, including \texttt{dudeney\_\allowbreak open\_\allowbreak problem\_\allowbreak 3\_\allowbreak disproof}, finite convex-polygon decompositions, path-connectedness (\texttt{IsPathConnected}), exact coverings, pairwise disjoint topological interiors, orientation-preserving isometries ($\det = +1$), and pairwise non-congruence. (The boundary-tracing verification of simple-polygonhood and exact vertex counts $3, 2m+2, 2m+2$ is given on paper in the proof of Theorem~\ref{thm:right}.)
    \item \texttt{EquilateralTriangleRectangles.lean} (1,179 lines): Verification of Theorems~\ref{thm:bang}--\ref{thm:eqconstructions}, including the chord lemma (\texttt{eqTri\_chord}), Bang's Plank Theorem (\texttt{bang\_plank\_eqTri}), affine-linearity of planar isometries (\texttt{isometry\_\allowbreak coords\_\allowbreak unit\_\allowbreak linear}), the $k$-piece bounds (\texttt{eqTri\_\allowbreak k\_piece\_\allowbreak rect\_\allowbreak bound}, \texttt{eqTri\_\allowbreak three\_\allowbreak piece\_\allowbreak rect\_\allowbreak bounds}), generalized Lemma~14 (\texttt{eqTri\_\allowbreak no\_\allowbreak two\_\allowbreak piece\_\allowbreak dissection\_\allowbreak open\_\allowbreak interval}, \texttt{eqTri\_\allowbreak three\_\allowbreak piece\_\allowbreak one\_\allowbreak vertex\_\allowbreak per\_\allowbreak piece}), and both flip-free convex 3-piece dissections (\texttt{equilateral\_\allowbreak triangle\_\allowbreak master\_\allowbreak summary}).
\end{itemize}
\end{sloppypar}

\section{Conclusion}

Theorem~\ref{thm:right} shows that Open Problem~3 of~\cite{DKU26} has a negative answer as stated for general triangles, so any positive finiteness theorem must exclude right triangles. For the natural restriction to an equilateral triangle $T_{\mathrm{eq}}(2)$, Theorems~\ref{thm:bang}--\ref{thm:eqconstructions} restrict every achievable 3-piece rectangle $W \times H$ ($W \ge H$, $WH = \sqrt{3}$) to $W \in [3^{1/4}, 3]$, establish corner separation (and impossibility of 2-piece dissections) across Zone~I ($[3^{1/4}, \sqrt{3})$), and exhibit two flip-free convex 3-piece rectangles in Zone~II ($[\sqrt{3}, 3]$). Determining whether $T_{\mathrm{eq}}(2)$ admits only finitely many 3-piece rectangles (and enumerating all achievable aspect ratios in Zones~I and~II) remains open.

\paragraph{Acknowledgements.}
The mathematical constructions, proofs, and Lean~4 formalizations in this note were developed interactively with an AI assistant under the author's direction and review; all formal statements and proofs were independently verified by the Lean~4 kernel.

\end{document}